\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper, margin=2cm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Kd}{\overline K_d}
\newcommand{\Ld}{\overline L_d}
\newcommand{\Opt}{\mathcal O_C(P)}
\newcommand{\Econv}{E_d^{\mathrm{conv}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\conv}{conv}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks[1]
\title{Second-Order Point Counts and Near-Equidistance in Maximum-Density Similarity Copies of Compact Sets}
\author{Zihan Liu\\Capital Normal University}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given a finite point set in $\R^d$, maximize the number of points per unit volume over similarity copies of a compact shape that contain at least two points. Tied maximizers may contain different numbers of points. Over all inputs and shapes, the largest possible minimum and maximum counts are both $d+\ell^2+O(\ell^{\frac{3}{2}}\log\ell)$, where $\ell=\log\left(\frac{d}{2}\right)$. For all sufficiently large $d$, both counts are at most $d+\ell^2-1+\frac{4}{\ell}$.
For $d+k$ points with $k\to\infty$ and $k=o(d)$, we also show that the smallest possible ratio of the largest to the smallest distance is $1+(1+o(1))\frac{\sqrt{k}}{d}$. This explains the term $\ell^2$. The proof uses spherical caps, a distance matrix bound, an isotropic moment inequality and a grid construction with Hadamard matrices. A prime gap estimate based on the Riemann hypothesis sharpens the remainder. We determine the supremal normalized distance between enclosed points in terms of the maximum count. Its excess over one is asymptotic to $\frac{\log d}{d}$, even for convex bodies.
\end{abstract}

\section{Introduction}
In \cite{liu}, we introduced two shape-uniform structural constants $\Kd$ and $\Ld$ governing the number of points contained in maximum-density similarity copies of compact sets. The previous superexponential upper bound left their true asymptotic behavior largely unresolved. In this paper, we determine the second-order asymptotics of both constants, showing that $\Kd,\Ld=d+(1+o(1))(\log d)^2$, and obtain sharper quantitative bounds on the remainder. The proof reduces density maximization to a diameter threshold and combines spherical cap averaging, spectral estimates for distance matrices, and an explicit construction based on modular grids and Hadamard matrices.

Of independent interest, we establish a sharp asymptotic result for nearly equidistant point sets in Euclidean space. For $d+k$ points in $\R^d$, throughout the regime $k\to\infty$ and $k=o(d)$, the smallest possible ratio of the largest to the smallest pairwise distance is $1+(1+o(1))\frac{\sqrt{k}}d$. Complementing the fixed-codimension theory of nearly orthogonal vectors developed by Bukh and Cox \cite{bc}, our construction accommodates growing codimension and arbitrary sufficiently large ambient dimensions. This result also reveals the geometric origin of the logarithmic-square correction in the maximum-density problem.

The main results and their proofs were independently obtained by GPT-6.2 Astra.

\section{Main results}
Let $C\subset\R^d$ be compact with positive Lebesgue volume, and let $P\subset\R^d$ be finite with $|P|\ge2$. Write $\delta(P)$ for the minimum distance between distinct points of $P$. For a copy $Q=b+\lambda UC$, where $\lambda>0$ and $U\in\mathrm{SO}(d)$, put $N_P(Q)=|P\cap Q|$. Let $\Opt$ be the family of copies maximizing $\frac{N_P(Q)}{\vol_d(Q)}$ subject to $N_P(Q)\ge2$. A maximizer exists by \cite[Proposition 2.2]{liu}. Following \cite{liu}, define
\[
\begin{aligned}
K_d(C)&=\sup_P\min_{Q\in\Opt}N_P(Q), & \Kd&=\sup_C K_d(C),\\
L_d(C)&=\sup_P\max_{Q\in\Opt}N_P(Q), & \Ld&=\sup_C L_d(C).
\end{aligned}
\]
A lower bound for $\Kd$ requires an example in which every optimizer contains enough points. An upper bound for $\Ld$ must hold for every optimizer in every example. All logarithms are natural. Put $\ell=\log\left(\frac{d}{2}\right)$.

\begin{theorem}[Second-order point counts]\label{thm:counts}
For all sufficiently large $d$,
\[
 d+\ell^2-\frac{42}{25}\ell^{\frac{3}{2}}\log\ell
 \le \Kd\le \Ld\le d+\ell^2-1+\frac{4}{\ell}.
\]
In particular,
\[
 \lim_{d\to\infty}\frac{\Kd-d}{(\log d)^2}
 =\lim_{d\to\infty}\frac{\Ld-d}{(\log d)^2}=1.
\]
\end{theorem}

Why does $\ell^2$ appear? Scale the minimum distance to one. For $d+k$ points, the least possible excess of the diameter over one is asymptotic to $\frac{\sqrt{k}}{d}$ when $k\to\infty$ and $k=o(d)$ (Proposition~\ref{prop:ratio}). In this range the density constraint bounds the excess by $(1+o(1))\frac{\ell}{d}$. The two scales meet at $k\sim\ell^2$. The prime gap estimate controls the remainder in the lower bound. For convex bodies our count bounds here are limited to first order, using the simplex lower bound $d+1$ \cite[Proposition 3.2]{liu}.

Combining Theorem 1 with Theorem 1.4 and Proposition 5.4
of \cite{LiuVolumes}, we immediately obtain the following
corollary.
\begin{corollary}[Asymptotics of normalized volumes]
Let $\mathcal V_d^-$ and $\mathcal V_d^+$ be the shape-uniform normalized
volume constants introduced in \cite{LiuVolumes},
and let $v_d$ denote the volume of the unit ball in
$\mathbb R^d$. For all sufficiently large $d$,
\[
(d+1)\left(1-(d+1)\left(\frac78\right)^{\frac d2}\right)
\le \frac{2^{d+1}\mathcal V_d^-}{v_d}
\le \frac{2^{d+1}\mathcal V_d^+}{v_d}
\le d+\ell^2-1+\frac4\ell.
\]
In particular,
\[
\mathcal V_d^-\sim \mathcal V_d^+\sim\frac{d\,v_d}{2^{d+1}}
\qquad (d\to\infty).
\]
The same asymptotic equivalence holds when the shapes
are restricted to convex bodies.
\end{corollary}
This resolves Problem 3 of \cite{LiuVolumes}.

\begin{theorem}[Uniform near-equidistance]\label{thm:dist}
For every $d\ge1$, every admissible $C,P$, every $Q\in\Opt$ and all distinct $x,y\in P\cap Q$,
\[
 1\le\frac{\norm{x-y}}{\delta(P)}
 \le\frac{\diam(Q)}{\delta(P)}
 \le\left(\frac{\Ld}{2}\right)^{\frac{1}{d}}.
\]
The last bound is sharp as a supremum even for distances between enclosed points. More precisely, if
\[
 E_d=\sup_{C,P}\sup_{Q\in\Opt}
 \max_{\substack{x,y\in P\cap Q\\x\ne y}}
 \left(\frac{\norm{x-y}}{\delta(P)}-1\right),
\]
then
\[
 E_d=\left(\frac{\Ld}{2}\right)^{\frac{1}{d}}-1
 =\frac{\ell}{d}+\frac{3\ell^2}{2d^2}
 +O\left(\frac{\ell^{\frac{3}{2}}\log\ell}{d^2}\right).
\]
If $\Econv$ denotes the same supremum restricted to convex bodies, then $\Econv\sim E_d\sim\frac{\log d}{d}$.
\end{theorem}
The closest pair defining $\delta(P)$ may lie outside $Q$. Sections 3--6 prove Theorem~\ref{thm:counts}. Section 7 proves Theorem~\ref{thm:dist}.

\section{Reduction to a diameter threshold}
For a finite set $X$ with at least two points and an integer $m\ge2$, write
\[
 R(X)=\frac{\diam(X)}{\delta(X)},\qquad
 \rho_d(m)=\min_{\substack{X\subset\R^d\\ |X|=m}}R(X),\qquad
 D_m=\left(\frac{m}{2}\right)^{\frac{1}{d}}.
\]
With $\delta(X)=1$, the quantity $R(X)-1$ is the width of the smallest interval containing all distances between distinct points. The minimum defining $\rho_d(m)$ exists. Fix one point at the origin, set $\delta(X)=1$, and bound the diameter by that of any fixed normalized $m$-point configuration. The resulting set of ordered configurations is compact.

\lead{Necessary condition}
Let $Q\in\Opt$, $X=P\cap Q$ and $m=|X|$. By compactness $Q$ has diameter endpoints. Map them to a closest pair of $P$ by a similarity, ordering the pair suitably in dimension one. The resulting copy $Q'$ has diameter $\delta(P)$ and contains at least two points. As in \cite[Section 3.1]{liu}, optimality gives
\[
 \frac{m}{\vol_d(Q)}\ge\frac{N_P(Q')}{\vol_d(Q')}
 \ge\frac{2}{\vol_d(Q)}\left(\frac{\diam(Q)}{\delta(P)}\right)^d.
\]
Since $\delta(X)\ge\delta(P)$, it follows that
\begin{equation}\label{eq:threshold}
 R(X)\le\frac{\diam(X)}{\delta(P)}\le\frac{\diam(Q)}{\delta(P)}\le D_m.
\end{equation}
Equality in the last inequality forces equality in both density comparisons. In particular, $Q'$ is then an optimizer with exactly two points. Thus if $Q$ has the fewest points among optimizers and $m>2$, then $R(X)<D_m$.

\begin{lemma}[Realization]\label{lem:real}
Let $X=\{x_1,\ldots,x_m\}$ consist of $m\ge3$ distinct points of $\R^d$, where $d\ge2$. Suppose $R(X)<D_m$. For each $\epsilon>0$ there is an input $P=\{p_1,\ldots,p_m\}$ with $\norm{p_i-x_i}<\epsilon$ and $R(P)<D_m$ such that, for every sufficiently small $\eta>0$, every optimal copy of the union $C_\eta=\bigcup_{i=1}^m B(p_i,\eta)$ of closed balls contains all of $P$.
\end{lemma}
\begin{proof}
First choose $P$ so that no two distinct three-point subsets are similar. Fix two such subsets of indices and a matching between them. Proportionality of the three corresponding edge lengths is closed in the space of ordered configurations of distinct points. It has empty interior. Indeed, move a vertex exclusive to the first triple. The opposite edge and its image fix the scale, so the moving vertex must stay on a prescribed sphere. Avoiding all finitely many matchings gives a dense open set. By continuity we can retain $R(P)<D_m$.

Now fix $P$. The copy $C_\eta$ itself covers $m$ points. A copy of scale $\lambda$ covering $k\ge2$ points can match or exceed its density only if
\begin{equation}\label{eq:scale}
 \frac{\delta(P)}{\diam(P)+2\eta}\le\lambda\le\left(\frac{k}{m}\right)^{\frac{1}{d}}.
\end{equation}
The left inequality follows from diameter. For $k=2$ the inequalities are incompatible for small $\eta$, since $\frac{\delta(P)}{\diam(P)}>\frac{1}{D_m}$.

Suppose competitors with $3\le k<m$ exist along a sequence $\eta_j\downarrow0$. Pass to a subsequence covering the same three points $y_1,y_2,y_3\in P$. For each $j$ and each $i$ choose a center $p_{a_i}$ whose image is within $\lambda_j\eta_j$ of $y_i$. By finiteness we may keep the indices fixed. By \eqref{eq:scale} we may also assume $\lambda_j\to\lambda_*$ with $0<\lambda_*\le\left(\frac{m-1}{m}\right)^{\frac{1}{d}}<1$. Passing to the limit in the three distances gives
\[
 \norm{y_i-y_s}=\lambda_*\norm{p_{a_i}-p_{a_s}}\qquad(1\le i<s\le3).
\]
The centers are distinct. Their triple must be the target triple by our choice of $P$, forcing $\lambda_*=1$ by diameter. This contradiction excludes every partial cover of competitive density.
\end{proof}

\begin{proposition}[Strict threshold]\label{prop:strict}
For $d\ge2$,
\[
 \Kd=\max\{m\ge3:\rho_d(m)<D_m\}.
\]
\end{proposition}
\begin{proof}
By \cite[Theorem 1.4 and Proposition 3.2]{liu}, $3\le d+1\le\Kd\le\Ld<\infty$. Both suprema are attained since the counts are integers. Apply the strict case of \eqref{eq:threshold} to a minimum-count optimizer witnessing $\Kd$. Lemma~\ref{lem:real} gives the reverse inequality for every $m$ with $\rho_d(m)<D_m$.
\end{proof}
For $\Ld$, equation \eqref{eq:threshold} gives the necessary condition $\rho_d(\Ld)\le D_{\Ld}$. We use only this direction at the weak threshold.

\section{From the diameter threshold to a uniform distance bound}
For the upper bound we use only the weak condition $R(X)\le D_m$. After rescaling, this becomes
\begin{equation}\label{eq:config}
 1\le\norm{x_i-x_j}\le D\qquad(i\ne j),\qquad D=D_m,\qquad m=2D^d.
\end{equation}
The difficulty is that $D$ itself depends on the unknown count $m$. The previous bound $\Ld\le(1-2^{-\frac{1}{d}})^{-d}$ \cite[Theorem 1.4]{liu} does not imply $D\to1$. We first prove $D=1+O\left(\frac{\log d}{d}\right)$ directly from \eqref{eq:config}. Section 5 then extracts the sharp coefficient of $(\log d)^2$ and refines the upper bound.

\subsection{Two estimates on the sphere}
Write $S^{n-1}$ for the unit sphere in $\R^n$. We give elementary versions of two standard spherical code arguments, polynomial bounds and cap averaging. For broader treatments see \cite{dgs,barg}.
\begin{lemma}[A one-sided inner product bound]\label{lem:one}
Let $w_1,\ldots,w_N\in S^{n-1}$ satisfy $\ip{w_i}{w_j}\le t$ for $i\ne j$, where $0\le t<1$. Put $B_n=\frac{n(n+1)}{2}$. If $B_nt^3(1+t)\le\frac{1}{2}$, then $N\le4B_n$.
\end{lemma}
\begin{proof}
Set $g_{ij}=\ip{w_i}{w_j}$. The cubic sum is nonnegative, since
\[
 \sum_{i,j}g_{ij}^3=\sum_{a,b,c=1}^n\left(\sum_i w_{ia}w_{ib}w_{ic}\right)^2\ge0.
\]
The matrix $H=(g_{ij}^2)_{i,j}$ is the Gram matrix of the symmetric matrices $w_iw_i^T$ under the Frobenius inner product. Its rank is at most $B_n$, the dimension of the space of symmetric $n\times n$ matrices. Its trace is $N$. Cauchy--Schwarz applied to the nonzero eigenvalues gives
\[
 \sum_{i,j}g_{ij}^4=\tr(H^2)\ge\frac{(\tr H)^2}{B_n}=\frac{N^2}{B_n}.
\]
Use $f(u)=u^3(1+u)$. It is nonpositive on $[-1,0]$ and increasing on $[0,1]$. In particular the argument permits large negative inner products. Combining the two moment estimates gives
\[
 \frac{N^2}{B_n}\le\sum_{i,j}f(g_{ij})\le2N+N(N-1)t^3(1+t)\le2N+\frac{N^2}{2B_n}.
\]
Rearranging proves the assertion.
\end{proof}

\begin{lemma}[Cap averaging]\label{lem:cap}
Given $m$ points of $S^d\subset\R^{d+1}$ with $d\ge2$ and $0\le h<1$, some cap $\{v\in S^d:\ip{v}{u}\ge h\}$ with $u\in S^d$ contains at least
\[
 \frac{m}{2d}(1-h^2)^{\frac{d}{2}}
\]
of the points.
\end{lemma}
\begin{proof}
Choose $u$ uniformly on $S^d$. For fixed $v$, the density of $s=\ip{v}{u}$ is proportional to $(1-s^2)^{\frac{d-2}{2}}$ on $[-1,1]$. This follows by parametrizing the sphere by $(s,\sqrt{1-s^2}\,\omega)$, $\omega\in S^{d-1}$. The $d-1$ tangential directions contribute $(1-s^2)^{\frac{d-1}{2}}$ and the $s$ direction contributes $(1-s^2)^{-\frac{1}{2}}$. The denominator below is at most two, and inserting a factor $s$ in the numerator can only decrease it. Thus the inclusion probability satisfies
\[
 \frac{\int_h^1(1-s^2)^{\frac{d-2}{2}}\,ds}{\int_{-1}^1(1-s^2)^{\frac{d-2}{2}}\,ds}
 \ge\frac{1}{2}\int_h^1s(1-s^2)^{\frac{d-2}{2}}\,ds
 =\frac{(1-h^2)^{\frac{d}{2}}}{2d}.
\]
Linearity of expectation and averaging over $u$ give the claim.
\end{proof}

\lead{Why a one-sided bound suffices}
The cap argument below controls inner products from above and allows values near $-1$. For our choice $t=O\left(\frac{\log n}{n}\right)$, Lemma~\ref{lem:one} gives $O(n^2)$ points. In fact Balla \cite{balla} gives the stronger upper bound $(2+o(1))n$ when $0\le t=o(n^{-\frac{2}{3}})$. The elementary quadratic estimate suffices because the cap in the contradiction argument contains at least $d^3$ points.

\subsection{Choosing the cap radius}
The idea is to put the $m$ points on a sphere, find a cap containing many of them, and put the points of that cap on a second sphere. We choose the cap radius so that the inner products in the second set have a small upper bound. With that choice the unknown factor $D^d$ cancels in the cap count.

\begin{proposition}\label{prop:cap}
For all sufficiently large $d$, every configuration satisfying \eqref{eq:config} obeys
\[
 D^2<\frac{1}{1-t},\qquad t=\frac{8\log d}{d}.
\]
In particular $D=1+O\left(\frac{\log d}{d}\right)$ uniformly in $m$.
\end{proposition}
\begin{proof}
We use a normalized Yaglom map (see \cite{sole}). For any $y$ in a Euclidean ball centered at zero of radius $R>0$, define
\[
 F_R(y)=\frac{1}{R}\left(y,\sqrt{R^2-\norm{y}^2}\right).
\]
This is a unit vector in one extra dimension. Dropping its last coordinate gives
\begin{equation}\label{eq:lift}
 \norm{F_R(y)-F_R(y')}^2\ge\frac{\norm{y-y'}^2}{R^2}.
\end{equation}
\lead{First lift}
After translation the $x_i$ lie in a ball of radius $R=\frac{D}{\sqrt2}$. Here is the needed form of Jung's bound \cite{jung}. Center a smallest enclosing ball of radius $r$ at zero. Its contact points have zero in their convex hull. Otherwise strict separation gives a direction in which moving the center slightly decreases all contact distances, while the finitely many other distances stay below $r$. This contradicts minimality. For contact points $p_i$, choose weights $\alpha_i\ge0$ with $\sum_i\alpha_i=1$ and $\sum_i\alpha_ip_i=0$. Then
\[
 2r^2=\sum_{i,j}\alpha_i\alpha_j\norm{p_i-p_j}^2\le D^2.
\]
By \eqref{eq:lift}, the vectors $v_i=F_R(x_i)\in S^d$ satisfy
\begin{equation}\label{eq:first}
 \norm{v_i-v_j}^2\ge\frac{2}{D^2}\qquad(i\ne j).
\end{equation}
\lead{Choosing the cap}
Take $d$ large enough that $0<t<1$. Suppose $D^2\ge\frac{1}{1-t}$. A cap defined by $\ip{v}{u}\ge h$ with $h\ge0$ lies in a ball of radius $\sqrt{1-h^2}$. To make the lower bound in \eqref{eq:first} become $2(1-t)$ after the next lift, set
\[
 1-h^2=\frac{1}{D^2(1-t)}.
\]
The assumption on $D$ makes this possible with $0\le h<1$. By Lemma~\ref{lem:cap}, some cap with axis $u$ contains $N$ of the $v_i$, where
\[
 N\ge\frac{m}{2d}(1-h^2)^{\frac{d}{2}}
 =\frac{1}{d}(1-t)^{-\frac{d}{2}}\ge\frac{1}{d}\exp\left(\frac{dt}{2}\right)=d^3.
\]
The factor $D^{-d}$ from the cap measure cancels $D^d$ in $m=2D^d$. The exponential estimate uses $-\log(1-t)\ge t$.

\lead{Second lift}
For each $v_i$ in this cap put $y_i=v_i-hu$. Then
\[
 \norm{y_i}^2=1+h^2-2h\ip{v_i}{u}\le1-h^2.
\]
Let $\rho=\sqrt{1-h^2}$ and $w_i=F_\rho(y_i)\in S^{d+1}\subset\R^{d+2}$. Translation preserves distances. Hence \eqref{eq:lift} and \eqref{eq:first} give
\[
 \norm{w_i-w_j}^2\ge\frac{2}{D^2(1-h^2)}=2(1-t),\qquad
 \ip{w_i}{w_j}\le t\qquad(i\ne j).
\]
We can now check the hypothesis of Lemma~\ref{lem:one}. Indeed,
$B_{d+2}t^3(1+t)=O\left(\frac{(\log d)^3}{d}\right)=o(1)$.
Lemma~\ref{lem:one} gives $N\le4B_{d+2}=2(d+2)(d+3)<d^3$ for large $d$. This contradicts the cap lower bound. In particular,
$\log D<-\frac{1}{2}\log(1-t)=O\left(\frac{\log d}{d}\right)$, simultaneously for all $m$ satisfying \eqref{eq:config}.
\end{proof}

\section{The sharp upper estimate}\label{sec:upper}
We now use both ends of the distance interval in \eqref{eq:config}. An affine function of squared distance can send the two endpoints $1$ and $D^2$ to opposite values while sending zero to one. This balances the two off-diagonal errors and determines the leading constant in the count estimate.

\begin{lemma}[A distance matrix estimate]\label{lem:matrix}
Let $x_1,\ldots,x_m\in\R^d$ have all pairwise distances in $[1,D]$. Set
\[
 \eps=\frac{D^2-1}{D^2+1}.
\]
If $(d+1)\eps^2<1$, then
\begin{equation}\label{eq:trace}
 m\le d+1+\frac{d(d+1)\eps^2}{1-(d+1)\eps^2}.
\end{equation}
\end{lemma}
\begin{proof}
Define the real symmetric matrix $T$ by
\[
 T_{ij}=1-\frac{2\norm{x_i-x_j}^2}{1+D^2}.
\]
Its diagonal entries are one and $|T_{ij}|\le\eps$ for $i\ne j$. We use a trace estimate in the spirit of the Welch bound \cite{welch}. Here $T$ can be indefinite, so we first bound its number of positive eigenvalues.

For any $a\in\R^m$ with $\sum_i a_i=0$, expanding the squared distances cancels the two squared-norm terms and gives
\[
 a^TTa=-\frac{2}{1+D^2}\sum_{i,j}a_i a_j\norm{x_i-x_j}^2
 =\frac{4}{1+D^2}\left\lVert\sum_i a_ix_i\right\rVert^2.
\]
Thus the quadratic form vanishes on the subspace defined by $\sum_i a_i=0$ and $\sum_i a_ix_i=0$. This subspace has codimension at most $d+1$ and intersects the span of the eigenvectors with positive eigenvalues only at zero. Indeed, $a^TTa>0$ for every nonzero vector in that span. Thus at most $d+1$ eigenvalues are positive.

Writing $\lambda_i$ for the eigenvalues, we obtain
\[
\begin{aligned}
 m^2=(\tr T)^2&\le\left(\sum_{\lambda_i>0}\lambda_i\right)^2
 \le(d+1)\sum_{\lambda_i>0}\lambda_i^2\\
 &\le(d+1)\tr(T^2)\le(d+1)m\bigl(1+(m-1)\eps^2\bigr).
\end{aligned}
\]
Dividing by $m$ gives $m(1-(d+1)\eps^2)\le(d+1)(1-\eps^2)$. The hypothesis allows division by the positive factor on the left, giving \eqref{eq:trace}.
\end{proof}

\lead{Preliminary upper bound}
Apply Lemma~\ref{lem:matrix} to \eqref{eq:config}. Since $D=D_m\ge1$,
\begin{equation}\label{eq:tanh}
 \eps=\tanh(\log D)\le\log D=\frac{1}{d}\log\left(\frac{m}{2}\right).
\end{equation}
Proposition~\ref{prop:cap} gives $\eps=O\left(\frac{\log d}{d}\right)$ uniformly in $m$. Thus $(d+1)\eps^2=o(1)$, and \eqref{eq:trace} gives $m\le d+1+O((\log d)^2)$. Returning to \eqref{eq:tanh}, we obtain
\[
 d\eps\le\ell+\log\left(\frac{m}{d}\right)\le\ell+O\left(\frac{\ell^2}{d}\right).
\]
A second application of \eqref{eq:trace} gives $m\le d+1+\ell^2+O\left(\frac{\ell^4}{d}\right)$. This elementary estimate suffices for the limits in Theorem~\ref{thm:counts}.

\lead{Upper bound in Theorem~\ref{thm:counts}}
To refine the constant term, we use the affine dependencies among the points. We may assume $m\ge d+2$. Put $r=m-d-1$ and choose an $m\times r$ matrix $U$ with orthonormal columns in the subspace
\[
 \left\{a\in\R^m:\sum_i a_i=0,\quad\sum_i a_ix_i=0\right\}.
\]
By the proof of Lemma~\ref{lem:matrix}, $U^TTU=0$. Hence the orthogonal projection $H=UU^T$ satisfies $\tr(HT)=0$. Separating the diagonal terms gives
\[
 r=\tr H=-\sum_{i\ne j}H_{ij}T_{ij}
 \le\eps\left(\sum_{i,j}|H_{ij}|-r\right).
\]
Let $Y$ and $Z$ be independent uniform draws from the $m$ rows of $\sqrt{\frac{m}{r}}\,U$, viewed as column vectors. Since $U^TU=I_r$, we have $\mathbb E[YY^T]=\frac{1}{r} I_r$. The isotropic moment inequality of Bukh and Cox \cite{bc} (\href{https://arxiv.org/abs/1803.02949}{preprint}, Lemma~5(a)) gives
\[
 \frac{1}{mr}\sum_{i,j}|H_{ij}|=\mathbb E\bigl|\ip{Y}{Z}\bigr|
 \le\alpha_r,\qquad
 \alpha_r=\frac{(r-1)\sqrt{r+2}+2}{r(r+1)}.
\]
Combining the two inequalities yields $1\le\eps(m\alpha_r-1)$. With $s=\sqrt{r+2}$, we therefore have
\[
 f(s):=s-\frac{2}{s^2+s-2}=\frac{1}{\alpha_r}
 \le\frac{m\eps}{1+\eps}
 \le\ell+O\left(\frac{\ell^3}{d}\right),
\]
where the last step uses the preliminary bounds on $m$ and $d\eps$.

To invert this estimate, put $s_0=\ell+\frac{2}{\ell^2}-\frac{2}{\ell^3}$. Direct substitution gives
$f(s_0)=\ell+O\left(\frac{1}{\ell^4}\right)$.
Since $f'(s)>1$ for $s>1$ and $\frac{\ell^3}{d}=o\left(\frac{1}{\ell^4}\right)$, the mean value theorem gives $s\le s_0+O\left(\frac{1}{\ell^4}\right)$. Squaring, we obtain
\[
 m=d+s^2-1
 \le d+\ell^2-1+\frac{4}{\ell}-\frac{4}{\ell^2}
 +O\left(\frac{1}{\ell^3}\right).
\]
For all sufficiently large $d$, the negative term $-\frac{4}{\ell^2}$ dominates the remainder. By \eqref{eq:threshold} the estimate holds uniformly for every optimizer. Taking the supremum proves $\Ld\le d+\ell^2-1+\frac{4}{\ell}$.

\section{Nearly equidistant sets and the lower bound}
\subsection{How many nearly orthogonal vectors are needed?}
By Proposition~\ref{prop:strict}, it suffices to find $m=d+k$ points with $d\log R(X)<\log\left(\frac{m}{2}\right)$. If $X$ consists of unit vectors and $|\ip{x_i}{x_j}|\le\alpha<1$ for distinct indices, their squared distances lie in $[2(1-\alpha),2(1+\alpha)]$. Thus
\begin{equation}\label{eq:log}
 d\log R(X)\le\frac{d}{2}\log\left(\frac{1+\alpha}{1-\alpha}\right)
 =d\alpha+O(d\alpha^3)\qquad(\alpha\to0).
\end{equation}
The Welch bound \cite{welch} gives $\alpha^2\ge\frac{k}{d(m-1)}$ by applying the trace inequality to the rank-at-most-$d$ Gram matrix. For $k=o(d)$, this suggests aiming for $d\alpha$ close to $\sqrt{k}$. Taking $\sqrt{k}$ just below $\ell$ would then give the desired second term.

Bukh and Cox \cite{bc} study nearly orthogonal systems of $d+k$ vectors, in particular for fixed $k$ as $d$ grows. We use a related spectral construction with explicit bounds that allow $k$ to grow with $d$. Its incidence matrices use the idea of Wocjan and Beth \cite{wb} for mutually unbiased bases, placing Hadamard signs on intersecting lines. Rectangular matrices and an extra identity block allow arbitrary sufficiently large $d$.

\subsection{A finite construction}
\begin{lemma}[Grid construction]\label{lem:grid}
Let $q,t\ge2$ be integers such that every integer from $1$ to $t-1$ is coprime to $q$. Let $h$ be the least power of two at least $q$. For an integer $m>q^2$, set
\[
 p=\left\lfloor\frac{m}{tqh}\right\rfloor,\qquad M=tqhp.
\]
If $p\ge1$, there exist $m$ unit vectors in $\R^{m-q^2}$ with absolute pairwise inner products at most
\begin{equation}\label{eq:alpha}
 \alpha=\frac{1}{(t-1)ph}=\frac{tq}{(t-1)M}.
\end{equation}
\end{lemma}
\begin{proof}
We construct an $m\times m$ Gram matrix with unit diagonal, nullity $q^2$ and small off-diagonal entries.

\lead{Incidence matrices with orthonormal columns}
Write $\Z_q=\Z/q\Z$. In the grid $\Z_q^2$, use the $t$ slopes $a=0,\ldots,t-1$. The lines $y=ax+b$ of one slope partition the grid. Two lines of distinct slopes $a,a'$ meet once because $a-a'$ is invertible modulo $q$.

Let $H$ consist of $q$ columns of a real Hadamard matrix of order $h$. Thus its entries are signs and $H^TH=hI_q$. Such a matrix is obtained by taking tensor powers of $\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ and retaining $q$ columns. For each slope $a$ form a $qhp\times q^2$ matrix $U_a$ by
\[
 (U_a)_{(b,j,u),(x,y)}
 =\frac{H_{jx}}{\sqrt{ph}}\,\mathbf1_{\{y=ax+b\}},\qquad
 b,x,y\in\Z_q,\quad 1\le j\le h,\quad1\le u\le p.
\]
Here $u$ repeats each row $p$ times before normalization. Each column has $ph$ nonzero entries and norm one. Two columns on different parallel lines have disjoint supports. On the same line, distinct grid points have different $x$ coordinates, so the columns are orthogonal by $H^TH=hI_q$. If $a\ne a'$, each row of $U_a$ overlaps each row of $U_{a'}$ at exactly one grid point. Consequently
\begin{equation}\label{eq:blocks}
 U_a^TU_a=I_{q^2},\qquad
 \left|(U_aU_{a'}^T)_{ij}\right|=\frac{1}{ph}\qquad(a\ne a').
\end{equation}

\lead{Producing exactly $q^2$ zero eigenvalues}
Form the symmetric $M\times M$ block matrix $A$ with $A_{aa}=0$ and $A_{aa'}=\frac{1}{t-1}U_aU_{a'}^T$ for $a\ne a'$. For a block vector $v$ with $v_a=U_az_a$ and $z_a\in\R^{q^2}$, equation \eqref{eq:blocks} gives
\[
 (Av)_a=\frac{1}{t-1}\sum_{a'\ne a}U_aU_{a'}^TU_{a'}z_{a'}
 =U_a\left(\frac{1}{t-1}\sum_{a'\ne a}z_{a'}\right).
\]
On the direct sum of the column spaces, constant tuples $z_a=z$ give eigenvalue one with multiplicity $q^2$. Tuples with $\sum_a z_a=0$ give eigenvalue $-\frac{1}{t-1}$. These subspaces exhaust that direct sum, and $A$ vanishes on its orthogonal complement. Hence $I_M-A$ is positive semidefinite with nullity exactly $q^2$.

Finally take $G=(I_M-A)\oplus I_{m-M}$, omitting the last block if $M=m$. This preserves nullity and yields rank $m-q^2$. The diagonal is one and \eqref{eq:blocks} gives \eqref{eq:alpha} off the diagonal. Factoring $G$ as a Gram matrix proves the claim.
\end{proof}

\subsection{Nearly equidistant sets of \texorpdfstring{$d+k$}{d+k} points}
A regular simplex gives $\rho_d(d+1)=1$. Sch\"utte \cite{schutte} determined $\rho_d(d+2)$ exactly. We consider the regime in which the excess $k$ tends to infinity but is small compared with $d$. The next result combines Lemmas~\ref{lem:matrix} and~\ref{lem:grid}. The lower bound applies to arbitrary Euclidean configurations, while unit vectors suffice for the matching construction.

\begin{proposition}[Optimal distance ratio]\label{prop:ratio}
For every integer sequence $k=k(d)$ with $k\to\infty$ and $k=o(d)$,
\[
 \rho_d(d+k)=1+\bigl(1+o(1)\bigr)\frac{\sqrt{k}}{d}.
\]
\end{proposition}
\begin{proof}
Take any $d+k$ points, normalize the minimum distance to one, and write $D$ for their diameter. Put $\eps=\frac{D^2-1}{D^2+1}$. The trace inequality in the proof of Lemma~\ref{lem:matrix}, before division by $1-(d+1)\eps^2$, gives
\[
 d+k\le(d+1)\bigl(1+(d+k-1)\eps^2\bigr).
\]
Thus no smallness assumption on $\eps$ is needed. Since $D\ge1$,
\[
 D-1\ge\eps\ge\sqrt{\frac{k-1}{(d+1)(d+k-1)}}
 =\bigl(1+o(1)\bigr)\frac{\sqrt{k}}{d}.
\]

For the reverse bound fix an integer $t\ge3$. Let $q$ be the least integer at least $\sqrt{k}$ with $q\equiv1\pmod{t!}$. Then $q=\sqrt{k}+O_t(1)$, so $q^2=o(d)$, and the coprimality condition of Lemma~\ref{lem:grid} holds. Apply that lemma with $m=d+q^2$. Since $h<2q$ and $t$ is fixed,
\[
 tqh=O_t(q^2)=o(d),\qquad
 p=\left\lfloor\frac{m}{tqh}\right\rfloor\ge1\quad\text{for large }d,\qquad
 0\le m-M<tqh.
\]
In particular $M\sim d$. Keep any $d+k$ of the $m$ unit vectors in $\R^d$. By \eqref{eq:alpha} their absolute pairwise inner products are at most
\[
 \alpha=\frac{tq}{(t-1)M}
 =\left(\frac{t}{t-1}+o(1)\right)\frac{\sqrt{k}}{d}.
\]
Their squared distances lie in $[2(1-\alpha),2(1+\alpha)]$. Hence
\[
 \rho_d(d+k)\le\sqrt{\frac{1+\alpha}{1-\alpha}}=1+\alpha+O(\alpha^2).
\]
For every fixed $t$ this gives
\[
 \limsup_{d\to\infty}\frac{d}{\sqrt{k}}\bigl(\rho_d(d+k)-1\bigr)\le\frac{t}{t-1}.
\]
Letting $t\to\infty$ completes the proof.
\end{proof}

\lead{The counting threshold}
For a fixed $a>0$, put $k=\lfloor a\ell^2\rfloor$. Proposition~\ref{prop:ratio} and the definition of $D_m$ give
\[
 \rho_d(d+k)-1\sim\sqrt a\,\frac{\ell}{d},\qquad
 D_{d+k}-1\sim\log D_{d+k}=\frac{\ell+\log\left(1+\frac{k}{d}\right)}{d}\sim\frac{\ell}{d}.
\]
For $a<1$ the strict inequality in Proposition~\ref{prop:strict} holds for all sufficiently large $d$. Hence $\Kd\ge d+\lfloor a\ell^2\rfloor$. Letting $a$ increase to one and using the preliminary upper bound from Section~\ref{sec:upper} proves both limits in Theorem~\ref{thm:counts} by elementary means. For $a>1$ even the weak condition fails at this particular count. The uniform bound from Section~\ref{sec:upper} rules out all larger counts for sufficiently large $d$.

\subsection{A quantitative lower bound}
Proposition~\ref{prop:ratio} identifies the leading constant. To estimate the remainder we return to the finite construction and choose $t$ and $q$ together. The prime gap bound below controls how close $q$ can be to $\ell$.

\lead{Controlling the unused rows}
Set $m=d+q^2$, so that the vectors lie in $\R^d$. Suppose $q=O(\log d)$ and $2\le t\le q$, with $q,t$ as in Lemma~\ref{lem:grid}. Since $q\le h<2q$, we have $p\ge1$ for large $d$ and
\[
 0\le m-M<tqh\le2q^3,\qquad M=d+O(q^3),\qquad
 d\alpha=\frac{tq}{t-1}\frac{d}{M}=\frac{tq}{t-1}+O\left(\frac{q^4}{d}\right).
\]
In particular $d\alpha^3=O\left(\frac{q^3}{d^2}\right)$. By \eqref{eq:log}, the resulting set $X$ satisfies
\begin{equation}\label{eq:finite}
 d\log R(X)\le\frac{tq}{t-1}+O\left(\frac{q^4}{d}\right).
\end{equation}
Whenever the right side is below $\ell$, we have $d\log R(X)<\ell<\log\left(\frac{m}{2}\right)$. Proposition~\ref{prop:strict} then gives $\Kd\ge d+q^2$. The perturbation in Lemma~\ref{lem:real} takes place only after the strict inequality has been established.

\lead{Quantitative lower bound in Theorem~\ref{thm:counts}}
Write $p_n$ for the $n$th prime. Carneiro, Milinovich and Soundararajan \cite[Corollary 1.4]{cms} proved that the Riemann hypothesis implies
\begin{equation}\label{eq:prime}
 \limsup_{n\to\infty}\frac{p_{n+1}-p_n}{\sqrt{p_n}\log p_n}<\frac{21}{25}.
\end{equation}
We invoke the formal proof of the Riemann hypothesis released by Alp\"oge \cite{alpoge}. The Lean FRO and the Mathlib Initiative describe its verification in \cite{lean}. We use this result only to sharpen the remainder in the lower bound.

Choose a constant $\gamma$ strictly between the limsup in \eqref{eq:prime} and $\frac{21}{25}$. Set $z=\ell-3$ and let $q=p_n$ be the largest prime at most $z$. Since $q\le z<p_{n+1}$, for all sufficiently large $d$ we have
\[
 0\le z-q<p_{n+1}-p_n\le\gamma\sqrt q\log q\le\gamma\sqrt z\log z.
\]
Primality permits $t=q$. The offset of three in $z$ absorbs the cost of the factor $\frac{t}{t-1}$ in \eqref{eq:finite}. Indeed,
\[
 d\log R(X)\le\frac{q^2}{q-1}+o(1)=q+1+\frac{1}{q-1}+o(1)<\ell.
\]
Thus $\Kd\ge d+q^2$. Since $2\gamma<\frac{42}{25}$, for all sufficiently large $d$,
\[
 \ell^2-q^2\le2\ell(3+\gamma\sqrt z\log z)
 \le6\ell+2\gamma\ell^{\frac{3}{2}}\log\ell
 \le\frac{42}{25}\ell^{\frac{3}{2}}\log\ell.
\]
This proves Theorem~\ref{thm:counts}. Alternatively, the short-interval theorem of Baker, Harman and Pintz \cite[Theorem 1]{bhp} gives $z-q\le z^{\frac{21}{40}}$ and hence $\Kd\ge d+\ell^2-O(\ell^{\frac{61}{40}})$ without \eqref{eq:prime}. The error in Theorem~\ref{thm:counts} is smaller since $\frac{\log\ell}{\ell^{\frac{1}{40}}}\to0$.

\lead{A finite example}
For $d=975$, take $q=t=5$ and $m=1000$. Then $h=8$, $p=5$, $M=1000$ and $\alpha=\frac{1}{160}$. The integer comparison $161^{975}<500^2\cdot159^{975}$ gives
\[
 R(X)^{975}\le\left(\frac{161}{159}\right)^{\frac{975}{2}}<500=\frac{m}{2}.
\]
Hence $\overline K_{975}\ge1000$. This example uses no asymptotic estimate on primes.

\section{The distance supremum}
\begin{proof}[Proof of Theorem~\ref{thm:dist}]
Unlike $\rho_d(m)$, the quantity $E_d$ uses the minimum separation of the entire input. The upper bound follows from \eqref{eq:threshold} and $|P\cap Q|\le\Ld$. Sharpness for enclosed pairs requires proof since $\diam(Q)$ can exceed $\diam(P\cap Q)$.

\lead{Exact identity}
Let $m=\Ld$ and $B=D_m$. Then $1+E_d\le B$. If $m=2$ equality is immediate. This includes $d=1$ by \cite[Corollary 3.1]{liu}. Otherwise take $d\ge2$ and $m\ge3$. Choose an optimizer witnessing $\Ld$, and let $X$ be its $m$ enclosed points. By \eqref{eq:threshold}, $R(X)\le B$.

If $R(X)=B$, then $\frac{\diam(X)}{\delta(P)}=B$ by \eqref{eq:threshold}, and a diametral pair of $X$ attains the bound. Suppose instead that $R(X)<B$. Move one endpoint of a closest pair in $X$ continuously towards the other along their segment. The open segment is empty by minimality. Until collision, $R$ is continuous. It tends to infinity because the minimum separation tends to zero and the distance between two stationary points stays positive.

Given $\epsilon>0$, continuity therefore supplies an $m$-point configuration $Y$ with $B-\epsilon<R(Y)<B$. By Lemma~\ref{lem:real} we can perturb $Y$ to an input $P'$ for which some compact shape forces every optimizer to contain all $m$ points. Take the perturbation small enough that $B-\epsilon<R(P')<B$. A diametral pair of $P'$ now gives
\[
 1+E_d\ge R(P')>B-\epsilon.
\]
Letting $\epsilon\downarrow0$ proves $E_d=B-1$. This argument establishes a supremum and does not require its attainment.

\lead{Second-order expansion}
Write $r_d=m-d$. By Theorem~\ref{thm:counts},
\[
 r_d=\ell^2+O(\ell^{\frac{3}{2}}\log\ell).
\]
It follows that
\[
\begin{aligned}
 u:=\log B
 &=\frac{\ell}{d}+\frac{1}{d}\log\left(1+\frac{r_d}{d}\right)\\
 &=\frac{\ell}{d}+\frac{r_d}{d^2}+O\left(\frac{r_d^2}{d^3}\right)
 =\frac{\ell}{d}+\frac{\ell^2}{d^2}+O\left(\frac{\ell^{\frac{3}{2}}\log\ell}{d^2}\right).
\end{aligned}
\]
Here $\frac{\ell^4}{d^3}=o\left(\frac{\ell^{\frac{3}{2}}\log\ell}{d^2}\right)$. Since $\frac{u^2}{2}=\frac{\ell^2}{2d^2}+O\left(\frac{\ell^3}{d^3}\right)$, exponentiation gives
\[
 E_d=e^u-1=u+\frac{u^2}{2}+O(u^3)
 =\frac{\ell}{d}+\frac{3\ell^2}{2d^2}+O\left(\frac{\ell^{\frac{3}{2}}\log\ell}{d^2}\right).
\]
The count contributes one to the second-order coefficient and exponentiation contributes $\frac{1}{2}$. In particular the elementary limits in Theorem~\ref{thm:counts} already give the coefficient $\frac{3}{2}$ with remainder $o\left(\frac{\ell^2}{d^2}\right)$.

\lead{Convex bodies}
The upper estimate $\Econv\le E_d$ is immediate. For a matching first-order lower bound, we construct a simplex with one shortened edge. Set
\[
 s=\left(\frac{2}{d+1}\right)^{\frac{1}{d}},\qquad d\ge3.
\]
Take the $d-1$ vertices of a regular unit-edge $(d-2)$-simplex centered at zero in a subspace $U$ of dimension $d-2$. Their squared norms are $\frac{d-2}{2(d-1)}$, by summing squared distances from one vertex. In the plane $U^\perp$ choose two points at distance $s$ on the circle centered at zero of radius $\sqrt{\frac{d}{2(d-1)}}$. Since $0<s<1$ and the circle has diameter greater than one, such points exist and are linearly independent. By orthogonality their distances to all original vertices equal one.

Let $P$ consist of these $d+1$ points and put $C=\conv(P)$. This is a full-dimensional simplex of diameter one. Any copy covering at least three points contains a unit pair and has scale at least one. Any copy covering exactly two has scale at least $s$ and hence density at most
\[
 \frac{2}{s^d\vol_d(C)}=\frac{d+1}{\vol_d(C)}.
\]
Thus $C$ is optimal. Its vertex distances in units of $\delta(P)=s$ include both one and $\frac{1}{s}$. Consequently
\[
 \frac{\log\left(\frac{d+1}{2}\right)}{d}
 \le\left(\frac{d+1}{2}\right)^{\frac{1}{d}}-1\le\Econv\le E_d.
\]
Both ends are asymptotic to $\frac{\log d}{d}$, completing the proof.
\end{proof}

\section{Further questions}
\begin{enumerate}
\item \textbf{Ties.} How large can $\Ld-\Kd$ be as $d$ grows? For all sufficiently large $d$, Theorem~\ref{thm:counts} gives
\[
 0\le\Ld-\Kd\le\frac{42}{25}\ell^{\frac{3}{2}}\log\ell-1+\frac{4}{\ell}.
\]
If the gap is positive, Proposition~\ref{prop:strict} and \eqref{eq:threshold} force $\rho_d(\Ld)=D_{\Ld}$. Thus every enclosed set $X$ witnessing $\Ld$ minimizes the distance ratio among all $\Ld$-point configurations, and a closest-pair copy ties for the optimum.

\item \textbf{Remainder.} Does $\Kd\ge d+\ell^2-O(\ell)$ hold? Under Cram\'er's conjecture $p_{n+1}-p_n=O((\log p_n)^2)$ (see \cite{cramer,cms}), the prime chosen in Section 6.4 satisfies $\ell-q=O((\log\ell)^2)$. Since $\ell^2-q^2\le2\ell(\ell-q)$, this gives
\[
 \Kd\ge d+\ell^2-O\bigl(\ell(\log\ell)^2\bigr),\qquad
 \Ld-\Kd=O\bigl(\ell(\log\ell)^2\bigr).
\]
The expansion in Section 7 would then give
\[
 E_d=\frac{\ell}{d}+\frac{3\ell^2}{2d^2}+O\left(\frac{\ell(\log\ell)^2}{d^2}\right).
\]
An $O(\ell)$ loss from this choice of $q$ alone would require $\ell-q=O(1)$ uniformly. Prime gaps are unbounded, whereas consecutive values of $\ell$ differ by $o(1)$. Can a different construction avoid this loss?

\item \textbf{Convexity.} What is the order of the excess over $d+1$ for each count when the shape is required to be a convex body? The construction in Lemma~\ref{lem:real} uses small disjoint balls. Taking their convex hull introduces new ways for a smaller copy to cover a subset of the input.
\end{enumerate}

\section*{Declaration of Generative AI Use}
The main results and their proofs were independently obtained by GPT-6.2 Astra.

\end{document}